\pdfoutput=1
\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage{xcolor}
\definecolor{ink}{HTML}{144D64}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Low-energy configurations and free-energy fluctuations in the Gaussian Edwards-Anderson model},pdfauthor={Yan Ru Pei},pdfsubject={Working paper, v1},pdfkeywords={Edwards-Anderson model, spin glass, free energy, specific heat, Poisson process, functional central limit theorem}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Ent}{\mathsf H}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\paperdoi}{\\[3pt]\small\doi{10.5281/zenodo.25468695}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv~\texttt{#1}}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\La}{\Lambda_L}
\newcommand{\calH}{\mathcal H}
\newcommand{\tX}{X_{L,\tau}}

\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\rank}{rank}
\makeatletter\g@addto@macro\bfseries{\boldmath}\makeatother
\title{\bfseries Low-energy configurations and free-energy fluctuations\\in the Gaussian Edwards--Anderson model}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA\quad
\href{https://orcid.org/0000-0002-6999-3691}{\small ORCID 0000-0002-6999-3691}}
\date{\normalsize December 2026\quad Working paper, v1\paperdoi}
\begin{document}
\maketitle
\begin{abstract}
How much does the free energy of a spin glass change between zero and
a small temperature $T$? In the Gaussian Edwards--Anderson model on
free cubes of volume $V$ in dimension $d\ge2$, we prove that the
disorder variance of this change is comparable to $VT^3$ uniformly
for $0<T\le1$. An entropy variance inequality controls the
contribution of all excitations. Isolating individual spins gives a
matching lower bound. As $T\downarrow0$ with $VT$ tending to a
positive finite value, every subsequential limit of the centered,
rescaled increment process contains an independent compensated Poisson
component. The remainder is unidentified. On fixed temperature
intervals including zero we give a quantitative Gaussian process
approximation in quadratic Wasserstein distance for the centered free
energy divided by $\sqrt V$. In the box or on its central plane,
observing $2^k$ distinct patterns on the $r$ sites costs energy of
order $k^2/r$ above the minimum for $C\log L\le k\le cr$, where $L$
is the side length. The specific heat per site averaged over $[T,2T]$
has order $T$ for $0<T\le1/2$ and $VT\ge C\log L$. Both orders hold
almost surely for all sufficiently large boxes.
\end{abstract}

\section{The thermal correction}

A two-level system with gap $a$ contributes $T\log(1+e^{-a/T})$
to the difference between the ground energy and the free energy.
This is of order $T$ for $a\le T$ and exponentially small in $a/T$
for $a\gg T$. If a box of volume $V$ contained order $V$ independent
such systems with a positive finite gap density at zero, order $VT$
of them would be active on average. One would expect fluctuations
of size $T\sqrt{VT}$. In a spin glass even two excitations far apart
can depend on the same ground state. Our aim is to establish the
fluctuation scale while allowing all configurations to compete.

Fix $d\ge2$, $L\ge2$ and $\La=\{1,\ldots,L\}^d$, of volume $V=L^d$.
Write $E_L$ for the internal nearest-neighbor edges. In the zero-field
Edwards--Anderson model with free boundary, set
\[
 H(\sigma)=-J\cdot w(\sigma),\qquad
 w_{xy}(\sigma)=\sigma_x\sigma_y,\qquad
 \sigma\in\{-1,1\}^{\La}.
\]
The $J_e$ are independent standard normal random variables, the same
at all temperatures. At $T>0$ put
\[
 Z_T=\sum_\sigma e^{-H(\sigma)/T},\qquad
 F_T=T\log Z_T,\qquad F_0=-\min_\sigma H(\sigma),\qquad D_T=F_T-F_0 .
\]
Thus $F_T$ is the negative of the usual free energy, and $D_T$ is
nonnegative. Gibbs expectation at fixed $J$ is denoted by
$\langle\cdot\rangle_T$. Write $U_T=\langle H\rangle_T$,
$U_0=\min H$, and $S_T=F'_T$ for the Gibbs entropy in nats.
Unsubscripted expectations, variances and laws refer to disorder.
All logarithms are natural unless the base is displayed. Constants
in $\asymp$, $c$ and $C$ may depend on $d$ and can change between uses.

\begin{theorem}[Fluctuations of the thermal correction]\label{var}
For the free Gaussian cubes above, uniformly in $L\ge2$ and $T>0$,
\[
 \Var S_T\le \E U'_T=T\E S'_T,\qquad
 \Var D_T\asymp V\min(T^3,1).
\]
For each $0<M<\infty$ the following family is tight in $C[0,M]$
over all $L\ge2$ and $\tau>0$,
\[
 \tX(u)=\frac{D_{\tau u}-\E D_{\tau u}}{\sqrt{V\tau^3}},
 \qquad 0\le u\le M .
\]
\end{theorem}

The first inequality compares fluctuations of entropy across samples
with the mean thermal heat capacity within a sample. Its use is
integral. A bound on the mean entropy at one temperature will
control the variance of the correction all the way down to zero.

\subsection{Two scales for the temperature process}

The next result separates a contribution from spins whose local
fields can be sampled independently. Its intensity depends on which
spins we isolate. Put
\[
 \psi_u(z)=u\log(1+e^{-2z/u})\quad(u>0,\ z\ge0),\qquad \psi_0(z)=0 .
\]

\begin{theorem}[An independent component under cooling]\label{cool}
In the setting of Theorem~\ref{var}, fix $0<M<\infty$ and let
$\tau\downarrow0$ along any sequence of box sizes such that
$V\tau\to\lambda\in[0,\infty]$. If $\lambda=0$, then $\tX\to0$
in probability in $C[0,M]$. For $\lambda>0$ every subsequential
limit has the law of $Y+W$ for independent continuous processes $Y,W$.
There is a constant $\rho>0$ depending only on the construction in
Section~\ref{shell} and $d$ with the following properties.
For $0<\lambda<\infty$,
\[
 W(u)=\lambda^{-1/2}\int_0^\infty\psi_u(z)\,\widetilde\Pi(dz),
\]
where $\widetilde\Pi$ is a Poisson random measure of intensity
$\lambda\rho\,dz/2$ minus that intensity. For $\lambda=\infty$,
$W$ is centered Gaussian. In both cases its covariance is
\[
 K(u,v)=\frac{\rho}{2}\int_0^\infty\psi_u(z)\psi_v(z)\,dz,
\]
strictly positive definite at any finite list of distinct positive
times.
\end{theorem}

The law of $Y$ may depend on the subsequence. In particular the case
$V\tau\to\infty$ identifies only a Gaussian summand. To obtain a
Gaussian approximation to the whole process we use a different
scale. Write
\[
 X_L(T)=\frac{F_T-\E F_T}{\sqrt V},\qquad
 (A_\tau f)(u)=\frac{f(\tau u)-f(0)}{\tau^{3/2}},
 \qquad \tX=A_\tau X_L .
\]
Use $W_2$ for the infimum of the root mean square distance over
couplings, with the uniform norm on paths and Euclidean norm on
vectors. Set $p=\log_d 2$ and $\delta_L=(\log L)^{-p}$.

\begin{theorem}[Gaussian approximation through zero]\label{process}
For free Gaussian cubes there is a continuous centered Gaussian
process $G$ on $[0,\infty)$ with
\[
 \Cov(G(s),G(t))=\lim_{L\to\infty}\Cov(X_L(s),X_L(t)),\qquad
 \E|G(t)-G(0)|^2\asymp\min(t^3,1).
\]
Its covariance is nonsingular at every finite list of distinct
nonnegative temperatures. For every $0<M<\infty$ it is almost surely
absolutely continuous on $[0,M]$ with
$\E\int_0^M|G'|^2\le C_d M^2$. On this interval
\[
 \begin{aligned}
 W_2(X_L,G)&\le C_{d,M}\delta_L^{1/4},\\
 W_2(A_\tau X_L,A_\tau G)&\le C_{d,M}(\delta_L/\tau^3)^{1/4}
 \quad (0<\tau\le1,\ \tau^3\ge\delta_L).
 \end{aligned}
\]
Thus if $\tau\downarrow0$ with $\tau^3(\log L)^p\to\infty$, every
subsequential path limit of $\tX$ is Gaussian and nondegenerate at
each positive time. Under the same cooling condition, for each fixed $u>0$,
\[
 \frac{D_{\tau u}-\E D_{\tau u}}{\sqrt{\Var D_{\tau u}}}
 \ \Longrightarrow\ N(0,1).
\]
\end{theorem}

The centering uses the exact finite-volume means. The comparison
process $A_\tau G$ varies with $\tau$. We do not establish a unique
limit of this family as $\tau\downarrow0$.

\subsection{The cost of seeing many patterns}

To count configurations one can also observe just part of the box.
Let $P=\{x\in\La:x_1=\lfloor L/2\rfloor\}$ be the central plane on
the left of the cut and $m=|P|=L^{d-1}$. For $U=P$ or $\La$ write
$r=|U|$ and define
\[
 N_U(a)=\#\{\sigma|_U:H(\sigma)\le U_0+a\},\qquad
 \Delta_U(k)=\min\{a\ge0:N_U(a)\ge2^k\}.
\]
Each restriction counts only once, however many extensions it has.
Fix a ground state. Let $M_U(T)$ be the largest number of connected
vertex sets for which reversing any $j$ of them raises the energy by
at most $jT$ and all subfamilies give distinct restrictions to $U$.
Reversal acts by multiplication by $-1$ at each site of a set. This
definition expresses freedom of choice among flips. It asserts no
independence of Gibbs samples.

All almost sure eventual statements below hold for any joint law
over box sizes with the specified marginals. The threshold for $L$
can depend on the realization. The estimates hold simultaneously
over the displayed ranges.

\begin{theorem}[Patterns and choices]\label{counts}
In free Gaussian cubes, almost surely for all sufficiently large $L$,
both $U=P$ and $U=\La$ satisfy
\[
 \Delta_U(k)\asymp k^2/r
 \quad(C_1\log L\le k\le c_1 r,\ k\text{ integral}),\qquad
 M_U(T)\asymp rT
 \quad(0<T\le1,\ rT\ge C_0\log L)
\]
for positive constants $C_1,c_1,C_0$ depending only on $d$.
The lower bound on the number of choices holds from every ground
state using separated nearest-neighbor pairs, straddling the cut for
$U=P$. In particular, for each fixed $a>0$, $\log N_U(a)$ is of
order $\sqrt{ar}$ as $L\to\infty$.
\end{theorem}

This counts arbitrary rearrangements in the upper bound on $N_U$.
The lower bound gives many small connected changes. It leaves the
energy of a single large connected change undetermined.

\begin{theorem}[Low-temperature thermodynamics]\label{thermo}
In free Gaussian cubes, put
$C_L(T)=U'_T/V=\Var_T(H)/(VT^2)$, where $\Var_T$ is Gibbs variance.
Almost surely for all sufficiently large $L$, uniformly for
$0<T\le1$ and $VT\ge C_0\log L$ with $C_0$ sufficiently large,
\[
 \frac{D_T}{V}\asymp T^2,\qquad
 \frac{S_T}{V}\asymp T,\qquad
 \frac{U_T-U_0}{V}\asymp T^2,\qquad C_L(T)\ge cT .
\]
In this range with $T\le1/2$ we also have
\[
 \frac1T\int_T^{2T} C_L(s)\,ds\asymp T .
\]
\end{theorem}

The matching upper bound on specific heat is for a temperature
average. No limiting coefficient is asserted.

\subsection{Precedents and proof strategy}

Fisher and Huse \cite[\S\S III, VI--VII, especially (6.2)]{FH}
argued that small droplets should produce a linear specific heat.
Their estimate of the free-energy fluctuations from active
deformations of a droplet wall already gives the power $T^{3/2}$
at fixed microscopic scale. In two dimensions Thomas, Huse and
Middleton \cite[pp.~2--3]{THM} used that power in discussing entropy
differences and temperature chaos for Gaussian bonds.
Theorem~\ref{var} concerns the bulk increment in a single box with
the boundary held fixed. It gives uniform bounds without postulating
a scaling law for the droplet energy.

Picco, Ritort and Sales \cite[(5)--(6) and subsequent discussion]{PRS}
expanded low-temperature quantities in level gaps. Their random-level
scenario with first-gap exponent $-d$ anticipates both linear specific
heat and the scale $VT$ in Theorem~\ref{cool}. Monthus and Le Doussal
\cite[(86)--(89)]{MLD} obtained the same elementary two-level
contribution in an effective description of a random-field chain.
A product over possible thermal choices alone gives no independence
of the random energy gaps. We obtain independent fields by revealing
only part of the disorder. A bound on the error from varying one
field at a time lets us keep the other excitations in the system.

The linear prediction has a competing extrapolation. For the
two-dimensional Gaussian model, Dimitrova \cite[\S V, Fig.~4]{D}
reported a fit proportional to $T^{1+\alpha}$ with
$\alpha=0.55(8)$. The lower bound in Theorem~\ref{thermo} precludes
an asymptotic $o(T)$ law for the corresponding thermodynamic
specific heat whenever it is obtained by pointwise limits of the
free-box values. Section~\ref{heatproof} discusses the limit in
detail. The result concerns extrapolation to zero temperature and
leaves the fit over its measured interval untouched.

Wehr and Aizenman \cite[Lemma~4.1 and \S5.2]{WA} used disjoint-block
projections for lower bounds on disorder fluctuations and asked
about Gaussian limits of extensive energies. Chatterjee
\cite[Theorems~1.1--1.2]{Ch} proved such limits in the random-field
Ising model. Here a uniform variance bound for changes of the
boundary \cite[Corollary~6]{Pei} controls the error of partitioning
a cube into smaller independent cubes. We use this comparison on
growing temperature grids. A lower bound on the smallest eigenvalue
of the grid covariance would be problematic as the mesh shrinks.
The approximation in Section~\ref{grid} avoids such an estimate
by smoothing both laws with the same amount of Gaussian noise.

Two elementary constructions link the results. A spanning tree
encodes the spins up to reversal. A partition sum over its bond
products controls both the mean entropy needed for Theorem~\ref{var}
and the number of low-energy patterns in Theorem~\ref{counts}.
Conversely, a connected shell of strong bonds isolates either a
pair of spins or a single spin. The pairs give the counting and
specific heat lower bounds, and the single spins give the
fluctuation lower bound and the independent process in
Theorem~\ref{cool}. Appendix~\ref{cut} uses the pairs across the
central plane to quantify the information needed to sample the two
halves of the cube.

\section{Counting configurations by tree products}\label{tree}

\subsection{A binary partition bound}

Independent perturbations of binary optimization problems are also
used to study the separation of the best and second-best solutions,
as in Beier and V\"ocking \cite{BV}. We need a bound that sums over
\emph{all} solutions, including those that differ from the best one
in many coordinates.

\begin{lemma}\label{binary}
Let $\mathcal A$ be a nonempty subset of $\{-1,1\}^q$, let $u_x$
be real numbers indexed by $\mathcal A$, and take independent real
random variables $J_1,\ldots,J_q$. For $s>0$ define
\[
 f_x=u_x+\sum_i J_i x_i,\qquad
 B_s(f)=\sum_{x\in\mathcal A} e^{-s(\max_y f_y-f_x)},\qquad
 a_i(s)=\sup_{b\in\R}\E e^{-2s|J_i-b|}.
\]
Then $\E B_s(f)\le\prod_i(1+2a_i(s))$. If each density is bounded
by $b_0$, then $\E B_s(f)\le(1+b_0/s)^q$. For any fixed atomless
law its function $a_i(s)$ decreases to zero as $s\to\infty$.
\end{lemma}

\begin{proof}
Induct from $q=0$, where $B_s=1$. At each prefix of length $q-1$
keep the larger of the two terms, or the only term if the prefix
has just one extension. Given $J_q$, their sum is $B_s$ on the
set of prefixes, with offset $\max_{\eta=\pm1}(u_{x,\eta}+\eta J_q)$
over the available extensions. The overall maximum is unchanged.
The induction hypothesis applies to the first $q-1$ variables.

For the smaller terms condition instead on the first $q-1$
variables. If both signs occur, their separate maxima are
$A_++J_q$ and $A_--J_q$, where $A_\pm$ are the maxima with the last
coupling omitted. Put $b=(A_--A_+)/2$. Choose as losing sign the one
with smaller maximum, breaking ties deterministically. At each prefix
with two terms the smaller one is at most the term of the losing sign.
Thus their sum is at most
\[
 e^{-2s|J_q-b|} B_s(f^{\rm lose}),
\]
where $f^{\rm lose}$ uses just the prefixes with this sign and omits
the last coupling. If only one sign occurs, there are no smaller
terms. For each of the two possible losing signs integrate over
the corresponding half-line of $J_q$. The weight integrates to
at most $a_q(s)$, or at most $b_0/(2s)$ under the density assumption.
The remaining partition sums for each fixed sign obey the induction
bound on averaging over the first $q-1$ variables. Adding the larger
terms completes both inductions.

For the last assertion, split at $|J_i-b|=s^{-1/2}$. Outside this
interval the contribution is at most $e^{-2\sqrt{s}}$. The mass
inside tends to zero uniformly in $b$ by uniform continuity of the
atomless distribution function.
\end{proof}

\subsection{Projection and entropy}

For this subsection take any deterministic connected set $U$ of
$r$ vertices and choose a spanning tree in $U$. Its $r-1$ edge
products $x$ determine the restriction of a spin configuration up to
one sign, fair given $x$ by reversal symmetry. Condition on all
couplings off the tree. Let $A(\sigma)$ be the corresponding part of
the score $-H(\sigma)$. Put
\[
 u_x(T)=T\log\sum_{\sigma:\,x(\sigma)=x} e^{A(\sigma)/T},\qquad
 u_x(0)=\max_{\sigma:\,x(\sigma)=x}A(\sigma),\qquad
 f_x(T)=u_x(T)+J_{\rm tree}\cdot x.
\]
The tree law at $T>0$ is proportional to $\exp(f_x(T)/T)$. At
$T=0$ the score $f_x(0)$ is the largest full score extending $x$.
Each $u_x$ is $V\log 2$-Lipschitz on $[0,\infty)$ because its
derivative is a conditional entropy and the log sum tends to the
maximum after multiplication by $T$.

Write $\Ent$ for Shannon entropy and
$\Ent_{1/2}(p)=2\log_2\sum_x\sqrt{p_x}$ for R\'enyi entropy, both
in bits. Jensen's inequality gives $\Ent\le\Ent_{1/2}$. Separating
the fair sign, for $\beta=1/T\ge B>0$ we obtain
\begin{equation}\label{entproj}
 \Ent_{1/2}(\sigma_U)
 =1+2\log_2 B_{\beta/2}(f(T))-\log_2 B_\beta(f(T))
 \le 1+2\log_2 B_{B/2}(f(T)).
\end{equation}
The upper bound extends to $T=0$ by continuity, with the uniform
law on minimizers there. For standard Gaussians set
$b_0=(2\pi)^{-1/2}$. Taking $U=\La$ and $B=1/T$, applying Jensen's
inequality and Lemma~\ref{binary} conditionally, and converting to
nats gives
\begin{equation}\label{entropymean}
 \E(S_T-\log 2)\le 2(V-1)\log(1+2b_0T)\le 4b_0VT.
\end{equation}
This is a bound in expectation at every temperature, with no
logarithmic loss.

For a simultaneous estimate suppose first that the couplings have
any common atomless law, still independent. Write $a(s)$ for their
common function in Lemma~\ref{binary}. For fixed $B$ use the $V+1$
temperatures $j/(BV)$, $0\le j\le V$. Moving to a neighboring grid
point changes each score gap by at most $2\log 2/B$ and hence
$\log B_{B/2}$ by at most $\log 2$. At grid points the offsets are
fixed given the other bonds. Markov's inequality and a union bound
give, except on a set of probability at most $(V+1)L^{-d-5}$,
\begin{equation}\label{net}
 \sup_{0\le T\le1/B}\log B_{B/2}(f(T))
 \le \log2+(d+5)\log L+2r a(B/2).
\end{equation}
With bounded density the last term can be replaced by $2rb_0/B$
when $b_0$ bounds the density.

Apply this to $U=P,\La$ and dyadic $B$ from $1$ up to and including
the first power of two at least $V$. The failure probabilities summed
over $L$, $U$ and $B$ are finite. By Borel--Cantelli, for Gaussian
couplings almost surely eventually
\begin{equation}\label{entnet}
 \Ent_{1/2}(\sigma_U)\le C(rT+\log L),\qquad 0\le T\le1 .
\end{equation}
Indeed choose the largest available $B\le1/T$, using the final
one also at zero. In the latter part of the grid $r/B\le1$ when
the final $B$ is used. For any atomless law first fix a dyadic $B$,
then let $L\to\infty$ and finally $B\to\infty$. Equations
\eqref{entproj} and \eqref{net} give
\begin{equation}\label{atomless}
 \lim_{\eta\downarrow0}\limsup_{L\to\infty}
 \sup_{0\le T\le\eta}\frac{\Ent_{1/2}(\sigma_U)}r=0
 \quad\text{almost surely}.
\end{equation}

\subsection{The minimum energy for a given number of patterns}

We first prove the lower bound on $\Delta_U(k)$ in
Theorem~\ref{counts}. Each tree product vector with an extension at
energy at most $U_0+a$ has $f_x(0)$ within $a$ of the best score.
Counting the two orientations gives for every $s>0$
\[
 N_U(a)\le 2e^{sa}B_s(f(0)).
\]
Take $s=Ar/k$, with $A$ large enough that $b_0/A\le(\log2)/8$.
Then $\E B_s(f(0))\le 2^{k/8}$ by Lemma~\ref{binary}. Outside an
event of probability at most $2^{-k/8}$, this partition sum is at
most $2^{k/4}$. At $a=(\log 2)k^2/(4Ar)$ the right side is then
at most $2^{1+k/2}<2^k$ for $k>2$. Summing the failures over
$k\ge C_1\log L$, both choices of $U$ and all $L$ proves the
almost sure eventual bound for $C_1$ sufficiently large.

\section{Separated pairs and thermal activity}\label{pairs}

\subsection{A local construction}

Disjoint local arrangements that admit flips from a ground state
have been used to bound ground-state degeneracy, for example by
Pack and Puri \cite[Definition~3.1 and Theorem~3.2]{PP}. For
continuous disorder we tune the cost of each flip in a prescribed
interval. The following construction works uniformly over all
exterior spins.

For $U=P$ or $\La$ place at least $\alpha r$ translates of
$[-3,3]^d\cap\Z^d$ in the box, for all large $L$. Mark in each
translate the edge corresponding to $(0,e_1)$, where $e_i$ is a
coordinate unit vector. For the plane put the first endpoint on
$P$. A spacing of eight in the $d-1$ transverse directions for $P$,
and in all $d$ directions for $\La$, ensures there are no edges
between these cubes. The shell obtained by deleting the two marked
endpoints is connected. A line parallel to $e_2$ contains at most one
deleted point, so every remaining vertex can reach the connected
outer boundary of the cube along such a line.

Call the $q=4d-2$ bonds joining the marked endpoints to the shell
the spokes and let $a$ be their sum. Impose the following conditions
in each cube. Exiting bonds have magnitude at most one. Shell bonds
have both endpoints in the shell and lie in $[A,A+1]$. The marked
bond lies in $[K,K+1]$, and each spoke has magnitude at most one.
Choose $A,K$ so large that
\[
 2A-2(q+2d7^{d-1})>1,\qquad 2K-2q>1 .
\]
Given any exterior, aligning a nonuniform shell with the endpoints
fixed improves the score by at least the first amount. One internal
disagreement disappears and the losses are bounded by the total
absolute spoke and exit weights times two. Flipping one endpoint of
a disagreeing pair improves the score by at least the second amount.
Hence every conditional minimizer has a uniform shell and an aligned
pair. Reversing the pair then costs $2|a|$.

Under the Gaussian law these conditions together with $|a|\le b$
have probability at least $c b$ for $0<b\le1$. Indeed, restrict all
but one spoke to $[-1/(4q),1/(4q)]$ and place the last one within
$b/2$ of the negative of their sum. The densities on these compact
intervals are bounded below. Equally, for $B\ge1$ the conditions
together with
\begin{equation}\label{interval}
 1/(8B)\le a\le1/(4B)
\end{equation}
have probability at least $c/B$, by integrating the last spoke over
the translated interval. Different cubes use disjoint bond sets.

\subsection{Proof of Theorem~\ref{counts}}

For the upper bound on $\Delta_U(k)$ take $b=A' k/r$, choosing
$A'$ so large that the mean number of successes is at least $2k$.
Restrict to $k\le c_1 r$ with $c_1\le1/A'$. By the Chernoff bound
the probability of fewer than $k$ successes is at most $e^{-k/4}$.
Sum as in the lower bound from Section~\ref{tree}. Starting from
any ground state, the marked pairs in $k$ successful cubes can be
reversed in every combination at total cost at most $2kb$. Indeed
a global minimizer minimizes on each cube with its exterior fixed,
and the changes on different pairs are additive. The restrictions
are distinct since one marked endpoint per cube is observed in $U$.
This completes the rank estimate. For fixed $a>0$, integers just
below a sufficiently small and just above a sufficiently large
constant times $\sqrt{ar}$ are both in its range eventually. They
bound $\log_2 N_U(a)$ from below and above, respectively.

For the lower bound on $M_U(T)$ use \eqref{interval} at all dyadic
$B\ge1$ with $r/B\ge C_0\log L$. With failure probability at most
$e^{-c r/B}$ each such $B$ gives at least $c' r/B$ successful cubes.
These bounds hold simultaneously almost surely eventually by
summation, increasing $C_0$ as needed. If $B\le1/T\le2B$, each pair
in these cubes costs between $T/4$ and $T$. Taking the largest dyadic
$B\le1/T$ gives the required family whenever $rT\ge C_0\log L$.

Conversely any $k$ members of an admissible family give
$\Delta_U(k)\le kT$. The lower bound on $\Delta_U(k)$ gives
$k\le CrT$ in its range. Smaller families have size $O(\log L)$,
absorbed in $O(rT)$. For a larger family take
$k=\lfloor c_1 r\rfloor$. This forces $T\ge c>0$, and the injection
of all subfamilies into restrictions bounds its size by $r$.
This proves Theorem~\ref{counts}.

\subsection{Proof of Theorem~\ref{thermo} and the heat comparison}\label{heatproof}

Define the log partition sum relative to the minimum,
\[
 g(\beta)=\log\sum_\sigma e^{-\beta(H(\sigma)-U_0)},\qquad
 \beta=1/T .
\]
Then $Tg(\beta)=D_T$, $-g'(\beta)=U_T-U_0$, and
$S_T=g(\beta)-\beta g'(\beta)$. A family of $M_{\La}(T)$ choices
contributes at least $(1+e^{-1})^{M_{\La}(T)}$ to the sum. On the
other hand $g\le S_T$, bounded above by $C(VT+\log L)$ by
\eqref{entnet}. This proves the asserted estimates on $D_T,S_T$ and
the upper bound on $U_T-U_0$.

For the other direction, $g$ is convex as a log sum of exponentials.
Choose a fixed $A>1$ sufficiently large. By increasing the threshold
$C_0$ by a factor of $A$ we have the preceding estimates also at
$T/A$. Consequently
\[
 U_T-U_0\ge \frac{g(\beta)-g(A\beta)}{(A-1)\beta}
 \ge \frac{(c-C/A)V}{(A-1)\beta^2},
\]
which proves the lower bound.

For specific heat use the successful cubes in \eqref{interval} for
$U=\La$ and condition in the Gibbs law on spins outside their union.
The energy is an exterior constant plus independent contributions
including the outgoing bonds of each cube. In each cube a conditional
minimizer and its pair reversal have conditional probabilities at
least $2^{-7^d}e^{-1}$ and energy difference at least $T/4$. Half
the mean squared difference of two independent draws therefore
bounds the conditional variance below by $cT^2$ per cube. Summation
over at least $c'VT$ cubes and total variance give $C_L(T)\ge cT$.
Finally, for $T\le1/2$,
\[
 \frac1T\int_T^{2T} C_L(s)\,ds
 =\frac{U_{2T}-U_T}{VT}\le \frac{U_{2T}-U_0}{VT}\le CT .
\]
The lower bound follows by integration. This proves
Theorem~\ref{thermo}.

To make the order of limits explicit, at each fixed $T\in(0,1/2]$
the lower bound on $C_L(T)$ holds eventually almost surely with
a deterministic coefficient independent of $T$. It therefore passes
to the lower limit in $L$ and, by Fatou's lemma, to
$\liminf_L\E C_L(T)$. Both bounds on the average pass to any limit
of the energy difference per site divided by $T$. For expectations
of this difference at fixed $T$ one may also use uniform integrability
since its absolute value is bounded by $2\sum_e|J_e|/(VT)$, uniformly
bounded in $L^2$ over $L$. Thus a heat law $o(T)$ is also excluded
if the limiting energy per site is absolutely continuous on compact
positive temperature intervals with that heat as its derivative.
Such a law would give an average $o(T)$ over $[T,2T]$. These
implications concern the same order of limits and normalization
as the per-site thermal quantity, in units of bond standard deviation
one. We require no interchange of a derivative and a volume limit.

\section{Entropy fluctuations and an isolated spin}\label{shell}

\subsection{The disorder seen from a Gibbs sample}

We now prove the upper bounds and tightness in Theorem~\ref{var}.
At fixed $J$ set $C=\Cov_T(w)$, the covariance matrix of the bond
products under the Gibbs law. Differentiation in finite volume gives
\begin{equation}\label{derivatives}
 S_T=\log Z_T+\beta U_T,\qquad
 \nabla_J S_T=-\beta^2 CJ,\qquad
 TS'_T=U'_T=\beta^2 J^\top CJ .
\end{equation}
Indeed $\nabla_J\log Z_T=\beta\langle w\rangle_T$ and
$\nabla_J\langle w\rangle_T=\beta C$, which cancel the first-order
terms in the entropy gradient. Almost surely, distinct edge product
vectors give different scores by independence and atomlessness.
Equal product vectors on a connected graph determine a configuration
up to global reversal. Thus $S_{0+}=\log 2$ almost surely.

To retain the covariance $C$ in a bound on $\Var S_T$, sample a spin
configuration $s$ given $J$ and set $x_{ab}=J_{ab}s_as_b$. Multiplying
each test configuration by $s$ preserves its score under this change.
Summing the joint density over $s$ and using Gaussian sign symmetry
shows that $x$ has density
\begin{equation}\label{post}
 2^V\gamma(x)\,\frac{\exp(\beta\sum_e x_e)}{Z_T(x)},
\end{equation}
where $\gamma$ is the standard Gaussian density on $\R^{E_L}$.
The entropy and thermal energy variance are unchanged sample by
sample. This density also occurs in Nishimori's correlated-disorder
model \cite[\S II A, (9)]{N}. For related uses of Brascamp--Lieb
after conditioning Gaussian disorder on Gibbs samples see Boursier
and Mourrat \cite[\S5, proof of Proposition~5.4]{BM} and
Pei \cite[proof of Theorem~2]{Concavity}.

The negative log density $Q$ in \eqref{post} satisfies
$\nabla^2Q=I+\beta^2 C(x)$. By the Brascamp--Lieb variance inequality
in the form of \cite[(1.3)]{CCL},
\begin{align*}
 \Var S_T
 &\le \E_x\!\left[\beta^4 x^\top C(x)(I+\beta^2 C(x))^{-1}C(x)x\right]\\
 &\le \E_x\!\left[\beta^2 x^\top C(x)x\right]=\E U'_T.
\end{align*}
The second inequality follows on each eigenspace from
$\beta^4 a^2/(1+\beta^2a)\le\beta^2a$ for $a\ge0$.
The potential is smooth with Hessian at least $I$. The density is
bounded by $2^V\gamma$ since the all-plus configuration occurs in
$Z_T(x)$. For fixed $L,T$ entropy is bounded and its gradient grows
at most linearly. These bounds justify the variance inequality,
also by cutting off the test on growing balls and using dominated
convergence.

The entropy increases with $T$ by \eqref{derivatives}. Tonelli's
theorem and \eqref{entropymean} now give for every $T>0$
\begin{equation}\label{integral}
 \int_0^T\Var S_t\,dt
 \le\int_0^T t\E S'_t\,dt
 \le T\E(S_T-\log2)\le 4b_0VT^2 .
\end{equation}
Since $S_t\le V\log 2$ and $F_t$ tends to $F_0$, we have
$D_T=\int_0^T S_t\,dt$, with centering commuting with integration.
Cauchy--Schwarz yields $\Var D_T\le4b_0VT^3$. Also $F_T$ and $F_0$
are each $1$-Lipschitz in any single coupling, by comparing scores
before summing or maximizing. Gaussian Poincar\'e therefore gives
$\Var D_T\le4|E_L|\le4dV$ for all $T$.

Rescaling \eqref{integral} shows that
\begin{equation}\label{sob}
 \E\int_0^M|\tX'(u)|^2\,du
 =\frac1{V\tau^2}\int_0^{\tau M}\Var S_t\,dt
 \le 4b_0 M^2 .
\end{equation}
An absolutely continuous path $f$ satisfies
$|f(t)-f(s)|\le |t-s|^{1/2}\norm{f'}_{L^2[0,M]}$.
As $\tX(0)=0$, Markov's inequality and Arzel\`a--Ascoli give
tightness.

\subsection{Leaving a uniform field unrevealed}

A single spin inside a strong shell has a two-level contribution
to the correction. The issue is to control the error made by
treating that shell as aligned. We use a bound for one shell,
uniform over the couplings in all the other cubes.

For $L\ge3$ pack cubes of side three with lower coordinates $1+4k$,
$k\ge0$, in each direction, keeping all cubes that fit. There are
$\lfloor(L+1)/4\rfloor^d\asymp V$ of them, with no edges between
different cubes. Mark the center of each cube. For $L=2$ take the
entire cube with one corner marked. The shell left on removing the
marked site is connected. For side three it is the union of the faces
linked by intersections. For side two every other vertex can reach
the opposite corner by moving away from the marked corner.

In each cube distinguish one spoke $x$ joining the marked site to
the shell. Require all internal shell bonds in $[A,A+1]$, all
exiting magnitudes at most one, and all other spokes of magnitude at
most $1/(8d)$. Write $a$ for the sum of the other spokes, so that
on this event $|a|\le1/4$. Sample all bonds except the distinguished
spokes first. In cubes meeting the requirements draw $x$ by a
mixture. Let $\phi$ be the standard normal density and choose a fixed
$p_*>0$ such that $p_*/2<\min_{[-1/4,9/4]}\phi$. With probability
$p_*$, select the cube and set $x=R-a$ for $R$ uniform on $[0,2]$.
Otherwise sample from the density
\[
 \frac{\phi(x)-(p_*/2)\mathbf 1_{[-a,2-a]}(x)}{1-p_*}.
\]
In ineligible cubes use the original Gaussian density. All
randomizations are independent between cubes. The conditional law
of each distinguished spoke after averaging this mixture is standard
normal for every choice of the other bonds, so the full product law
is preserved.

Let $\calH$ consist of the bonds other than distinguished spokes,
the selection indicators and the distinguished spokes at unselected
cubes. Given $\calH$, the $N$ selected uniforms $R_1,\ldots,R_N$
are independent. The indicators depend on disjoint sets of inputs.
The mean of $N$ is comparable to $V$, and
\begin{equation}\label{rho}
 N/V\longrightarrow \rho>0\quad\text{in probability as }L\to\infty .
\end{equation}
Indeed interior cubes have a common positive selection probability,
only $O_d(L^{d-1})$ cubes meet the boundary and $\Var N\le V$.
Thus $\rho$ is the interior selection probability divided by $4^d$.
The side-two cube also has positive selection probability.

In a selected cube the total absolute spoke weight is at most
three. Aligning a nonuniform shell with center and exterior fixed
therefore gains at least
\[
 g=2A-2(2d3^{d-1}+3)
\]
in score. Set $B=2^{3^d}$ and choose $A$ so that $g>0$ and
$Be^{-g}<1/10$. For a single selected cube $i$, restrict the
partition sum to uniform spins on its shell. This preserves the
maximum score. For each exterior assignment the discarded weight
is at most $Be^{-g/T}$ times the retained weight, by comparing with
an aligned assignment for each discarded one and counting possible
preimages. Summing preserves this ratio bound. In the restricted
sum the center gives the factor $2\cosh(R_i/T)$ independent of the
shell sign. Its contribution to the maximum is $R_i$. Consequently
\begin{equation}\label{oneshell}
 \begin{split}
 D_T&=A_i(T)+q_T(R_i)+E_i(T),\\
 q_T(r)&=T\log(1+e^{-2r/T}),\qquad
 0\le E_i(T)\le BT e^{-g/T},
 \end{split}
\end{equation}
where $A_i(T)$ is measurable given $\calH$ and the other uniforms.
Only this one shell has been restricted.

\subsection{Lower bounds for the variance}

For $0<T\le1$, compare $\E[D_T\mid\calH,R_i]$ at $R_i\le T/4$
and at $R_i\ge1$. The first value exceeds the second by at least
$T/5$ by \eqref{oneshell}, since
\[
 \log(1+e^{-1/2})-\log(1+e^{-2})-1/10>1/5.
\]
The two events have conditional probabilities $T/8$ and $1/2$.
Taking two independent draws of $R_i$ gives conditional variance
at least $T^3/400$ for the projection. Given $\calH$, the projections
centered by $\E[D_T\mid\calH]$ are mutually orthogonal. Each has
inner product with the centered $D_T$ equal to its own squared norm.
Subtracting their sum and using nonnegativity of the remaining
variance gives
\[
 \Var(D_T\mid\calH)\ge NT^3/400 .
\]
Averaging proves the lower bound at small temperatures.

At temperature one fix the disorder and selection and condition
the Gibbs law on spins outside all selected cubes. The energy splits
as in Section~\ref{heatproof}. Whenever $1/2\le R_i\le1$, reversing
the center of a conditional minimizer costs $2R_i\in[1,2]$ and
gives an assignment of conditional probability at least $e^{-2}/B$.
The sum of conditional minima including the exterior energy is at
least $U_0$. Averaging over the Gibbs law and then the disorder
gives $\E(U_1-U_0)\ge e^{-2}\E N/(4B)\ge cV$.

For $T\ge1$, monotonicity of $U_T$ and Gaussian integration by parts
give
\[
 \Cov(D_T,\norm J^2)=\E J\cdot\nabla_J D_T
 =-\E(U_T-U_0)\le-cV .
\]
Here the norm is Euclidean. Integration by parts applies to the
original Lipschitz function of the Gaussian bonds, whose ground
score gradient is almost surely the maximizing product vector.
As $\Var(\norm J^2)=2|E_L|$, Cauchy--Schwarz gives
$\Var D_T\ge c'V$. This completes Theorem~\ref{var}.

\section{The independent contribution under cooling}\label{component}

We prove Theorem~\ref{cool}. If $V\tau\to0$, the difference
$D_T-T\log2$ is nonnegative and increasing, with mean at most
$2b_0VT^2$ by \eqref{entropymean} and integration. Bounding both
the process and its mean at the right endpoint yields
\[
 \E\norm{\tX}_\infty\le4b_0M^2\sqrt{V\tau}\longrightarrow0 .
\]
The variance lower bound at a fixed positive time remains valid.
Rare samples can carry second moments even when the paths converge
to zero in probability.

Now suppose $V\tau\to\lambda>0$, allowing $\lambda=\infty$.
In particular $L\to\infty$. With the data of Section~\ref{shell}
write
\[
 Y_L=\E[\tX\mid\calH],\qquad W_L=\tX-Y_L .
\]
The conditional expectation can be formed by integrating the
derivative from zero after taking its conditional expectation, by
\eqref{sob} and Fubini. Both processes are tight by the derivative
bound and conditional Jensen.

\subsection{Removing the influence of the other spins}

Resampling any one selected uniform changes
$D_T-\sum_{i=1}^N q_T(R_i)$ by at most $BT e^{-g/T}$ by
\eqref{oneshell}. Conditional Efron--Stein gives
\[
 \Var\Big(D_T-\sum_i q_T(R_i)\,\Big|\,\calH\Big)
 \le NB^2T^2e^{-2g/T}.
\]
Thus for each fixed $u>0$, $W_L(u)$ differs in $L^2$ by $o(1)$ from
\begin{equation}\label{simple}
 \frac1{\sqrt{V\tau}}\sum_{i=1}^N
 \big(\psi_u(R_i/\tau)-\E[\psi_u(R_i/\tau)\mid\calH]\big).
\end{equation}
Indeed $q_{\tau u}(r)=\tau\psi_u(r/\tau)$ and the normalized error
variance is bounded by $B^2u^2 e^{-2g/(\tau u)}/\tau$, independently
of $V$. At $u=0$ both expressions vanish. An estimate on the sum
of the absolute errors from all shells would lose this uniformity.

\subsection{Conditional characteristic functions}

Take any real linear combination $h$ of finitely many $\psi_u$ and
write $s=\sqrt{V\tau}$. The functions are bounded and integrable
with exponentially decaying tails. Given $\calH$ the logarithm of
the characteristic function at argument one of the corresponding
linear combination of \eqref{simple} is
\begin{equation}\label{cf}
 \frac{N\tau}{2}\int_0^{2/\tau}
 \left(e^{ih(z)/s}-1-\frac{ih(z)}s\right)dz
 +O_h(N\tau^2/s^2).
\end{equation}
To see this, the uncentered factor from one uniform is
$1+(\tau/2)\int_0^{2/\tau}(e^{ih(z)/s}-1)\,dz$. Its deviation from
one is at most $\tau\norm h_1/(2s)$, which tends to zero. Expand
the logarithm at one for each factor and subtract the linear
centering term. The total remainder is $O_h(\tau)$ since $N\le V$.

Factor $N/(2V)$ out of the integral in \eqref{cf}. Its integrand now
has absolute value at most $h^2/2$ because
$|e^{ix}-1-ix|\le x^2/2$. By \eqref{rho} and dominated convergence
the exponents converge in probability to
\[
 \begin{cases}
 \displaystyle\frac{\rho\lambda}{2}\int_0^\infty
 \left(e^{ih(z)/\sqrt\lambda}-1-\frac{ih(z)}{\sqrt\lambda}\right)dz,
 &0<\lambda<\infty,\\[6pt]
 \displaystyle-\frac{\rho}{4}\int_0^\infty h(z)^2\,dz,
 &\lambda=\infty.
 \end{cases}
\]
These are the characteristic exponents in Theorem~\ref{cool}.
For finite $\lambda$ one can first integrate over a bounded interval
and use the ordinary Poisson formula, then extend by square
integrability. The conditional characteristic functions, bounded
by one, converge in $L^1$ to deterministic values. By the $L^2$
approximation this holds also for $W_L$.

Along any subsequence on which $\tX$ converges in law, extract a
further subsequence on which $(Y_L,W_L)$ converges jointly. Multiply
each conditional characteristic function of $W_L$ by any
characteristic factor from the $\calH$-measurable $Y_L$ and take
expectations. The $L^1$ convergence just proved factors the limit.
Continuous path laws are determined by finite-dimensional laws, so
the two limiting processes are independent and their sum realizes
the given subsequential law. This construction also gives a
continuous version of the process specified by the exponents.
The covariance follows by taking second derivatives. For distinct
positive $u$, $\psi_u(z)\sim u e^{-2z/u}$ as $z\to\infty$.
In a vanishing linear combination the slowest decay forces the
corresponding coefficient to vanish, and iteration eliminates the
others. This proves strict positive definiteness of the Gram kernel
$K$ and finishes Theorem~\ref{cool}.

\section{A Gaussian approximation on temperature grids}\label{grid}

We prove Theorem~\ref{process} by comparing the free energies with a
sum over independent tiles. The main estimate concerns the variance
of the error after centering. Its mean need not be small on the
scale $\sqrt V$.

\subsection{Conditioning on the exterior of a tile}

Here is the boundary estimate we use from
\cite[Corollary~6]{Pei}. In a free Gaussian cube of side $R\ge2$,
multiply the Boltzmann weights at $T>0$ by any deterministic finite
nonnegative function of the spins in the outermost layer, nonzero
somewhere. At $T=0$ maximize the score over the configurations
allowed by the weight. If $F_T^w$ and $F_T^{\widetilde w}$ are the
resulting scores at a common temperature, then
\begin{equation}\label{rim}
 \Var(F_T^w-F_T^{\widetilde w})\le C_d R^d(\log R)^{-p}.
\end{equation}
The constant is uniform in the temperature and the two weights.
At zero we will also use a finite deterministic bonus on the
outermost spins. This follows directly from the positive-temperature
case of \eqref{rim}. For a bonus $b$ take $w=\exp(b/T)$, then let
$T\downarrow0$. The log-sum approximation to the maximum has
deterministic error at most $TR^d\log 2$, so the variance bound
passes to the limit. In particular no bound on the size of a fixed
bonus is required.

Take any list of $k$ nonnegative temperatures $t_1,\ldots,t_k$.
Denote the vector $(X_L(t_j))_{j=1}^k$ by $Z_L$ in this section.
For dyadic $2\le R\le L$ tile from one corner with
$n=\lfloor L/R\rfloor^d$ disjoint cubes of side $R$. Let $Z_R^{(i)}$
be the centered free vector on tile $i$ using its own internal
edges and normalization $R^{-d/2}$. Put
\[
 \alpha=\frac{nR^d}{V},\qquad
 B_L=\sqrt{\frac{\alpha}{n}}\sum_{i=1}^n Z_R^{(i)},\qquad
 b_R(L)=(\log R)^{-p}+R^{-1}+R/L .
\]
We claim
\begin{equation}\label{tile}
 \E |Z_L-B_L|^2\le C_d k b_R(L).
\end{equation}

Group the independent bonds by tile interiors, with each remaining
edge in its own group. For $E_i$ denoting expectation in group $i$
alone, any square integrable vector $D$ satisfies
\[
 \E|D-\E D|^2\le\sum_i \E|D-E_iD|^2.
\]
Indeed the Doob increment on revealing group $i$ is the conditional
expectation of $D-E_iD$ given groups through $i$. Use orthogonality
of the increments and contraction of conditional expectation.

Apply this with $D=Z_L-B_L$, which is centered. Freeze all bonds
except those of a single tile interior. At $T>0$ sum over all spins
outside that tile. The exterior sum, including the crossing bonds,
depends only on the outermost spins of the tile and is fixed before
drawing the tile bonds. At zero temperature exterior maximization
gives a finite bonus with the same property. Thus each coordinate
of $\sqrt V D$ depends on the remaining group only through a
difference of the form in \eqref{rim}, with one weight free. The
contribution from the group is at most
$C_d k R^d(\log R)^{-p}/V$. There are $O_d(V/R)$ edges between tiles
and $O_d(VR/L)$ edges touching uncovered sites, since
$1-\alpha\le dR/L$. Each contributes at most $Ck/V$ by the
coordinate Lipschitz bound. This proves \eqref{tile}.

\subsection{Covariance convergence}

For a centered vector $Z$ let $\mathcal N_Z$ be its matching
centered Gaussian law. Each coordinate of $Z_L$ and of $B_L$ has a
uniformly bounded third absolute moment. For example, each is a
function of the independent standard Gaussians with Euclidean
Lipschitz constant at most $\sqrt d$ by the single-coordinate
bounds. Gaussian concentration gives the moment assertion. Thus
their second moments in Euclidean norm are at most $C_d k$ and their
third absolute moments at most $C_d k^{3/2}$ by Minkowski applied
to the sum of squares. The same estimates hold for their Gaussian
counterparts.

A joint centered Gaussian with the covariance of $(Z_L,B_L)$
realizes the same mean square discrepancy as \eqref{tile}, since
the discrepancy depends only on the covariance. Its second
marginal has the law of $\sqrt\alpha$ times a vector with law
$\mathcal N_{Z_R}$. Rescaling costs at most $C_d\sqrt k\,R/L$ in
$W_2$. Consequently
\[
 W_2(\mathcal N_{Z_L},\mathcal N_{Z_R})
 \le C_d\sqrt{k b_R(L)} .
\]
For a fixed grid, compare any two large sizes with the same $R$ and
then let $R\to\infty$. This gives a Cauchy family and in particular
convergence of covariances by Cauchy--Schwarz. The limiting
covariance defines a centered Gaussian law $\mathcal G$ on this
grid. Convergence of the covariance square roots, applied to a
common standard Gaussian vector, gives convergence to $\mathcal G$
in $W_2$, also for singular covariances. Letting $L\to\infty$ for
fixed $R$ in the preceding bound gives
\[
 W_2(\mathcal N_{Z_R},\mathcal G)
 \le C_d\sqrt{k((\log R)^{-p}+R^{-1})}.
\]
The constants are independent of the grid locations. Thus
$W_2(\mathcal N_{B_L},\mathcal G)\le C_d\sqrt{k b_R(L)}$ even for
a grid chosen separately at each $L$.

\subsection{Normal approximation for the independent sum}

We show that for $k\le C_*(1+\log L)$ with fixed $C_*$,
\begin{equation}\label{gridbound}
 W_2(Z_L,\mathcal G)\le C_{d,C_*}\sqrt{k\delta_L}.
\end{equation}
Take $R$ dyadic comparable to $\sqrt L$, so $n\asymp L^{d/2}$ and
$b_R(L)\le C_d\delta_L$ for large $L$. It remains to compare
$B_L$ to $\mathcal N_{B_L}$.

Smooth both laws by adding independent $N(0,h^2 I_k)$ noise, with
$h=n^{-1/12}$. If a test function is bounded by one, every third
directional derivative of its Gaussian convolution in a unit
direction is bounded by $Ch^{-3}$. Indeed integrate first along
that direction and use the $L^1$ norm of the third derivative of
the one-dimensional Gaussian density. Replace each independent
summand by its matching Gaussian, one at a time. Conditional on the
remaining summands, the terms through second order in the Taylor
expansion of the smoothed test cancel. The remainders are bounded
by $Ch^{-3}$ times the third absolute moments of the summands.
The total variation distance of the smoothed laws is therefore at
most
\[
 C_d h^{-3} n(\alpha/n)^{3/2}k^{3/2}
 \le C_d k^{3/2} n^{-1/4}.
\]

Couple the smoothed vectors on their common mass. On the event of
disagreement of probability $q$, H\"older bounds the root mean square
cost by the $L^3$ norm of the difference times $q^{1/6}$. The third
moment bounds above also hold after smoothing since $h\le1$. Removing
the smoothing costs at most $h\sqrt k$ on each side. Thus
\[
 W_2(B_L,\mathcal N_{B_L})
 \le C_d\sqrt k\left(n^{-1/12}+
             (k^{3/2}n^{-1/4})^{1/6}\right)
 =o(\sqrt{k\delta_L})
\]
uniformly in the indicated range of $k$. The triangle inequality,
\eqref{tile} and the Gaussian comparison prove \eqref{gridbound}.
Bounded sizes can be absorbed by the second moment estimates.

\subsection{Nonsingularity at fixed temperatures}

Fix distinct temperatures $t_1,\ldots,t_k\ge0$. We adapt the
independent-block projection in \cite[Lemma~4.1]{WA} to separate
their responses. For a unit vector $v\in\R^k$ put
$Y=\sum_j v_j F_{t_j}$. In a fixed interior cube $B$ let $g_B(z)$
be the conditional mean of $Y$ with its internal couplings set
to $z$, integrating all others against their original law.
It is $\sqrt k$-Lipschitz in the $\ell^1$ norm. For vertex-disjoint
cubes the centered conditional means are orthogonal and hence
\begin{equation}\label{proj}
 \Var Y\ge\sum_B\Var g_B(J_{E(B)}),
\end{equation}
as in the projection argument of Section~\ref{shell}.

Start with all internal edges zero. Set a single edge strictly in
the interior equal to $a>0$, or do so on a simple even cycle of
length $\ell\ge4$, leaving every other internal edge zero. These
changes separate exactly from the exterior because all other edges
incident to the chosen vertices are zero. At temperature $T>0$ the
one-edge response in $F_T$ is $f_T=T\log\cosh(a/T)$, and the cycle
response is $\ell f_T+h_T(\ell)$, where
\[
 h_T(\ell)=T\log(1+\tanh(a/T)^\ell).
\]
Indeed expand each bond weight as
$\cosh(a/T)(1+\sigma_x\sigma_y\tanh(a/T))$. Summing spins leaves
only even edge sets, the empty set and the full cycle in the cycle
case. At zero $f_0=a$ and $h_0(\ell)=0$ by maximization.

Rectangles in a coordinate plane realize every even length $\ell\ge4$.
The bases $\tanh(a/T)$ at distinct positive temperatures are distinct
in $(0,1)$. If a vector annihilates all the response vectors, it
annihilates the vectors $(h_{t_j}(\ell))_j$ after subtracting
$\ell$ times the edge response. Divide by the largest remaining
base to the power $\ell$ and let even $\ell\to\infty$. Its coefficient
must vanish. Repetition handles all positive temperatures and the
edge response handles temperature zero. A finite spanning list thus
fits in one fixed cube size.

By compactness of the unit sphere, for some $\eta>0$ every $v$ has
an absolute projected response at least $\eta$ somewhere in this
finite list. Balls of $\ell^1$ radius $\eta/(4\sqrt k)$ around zero
and the corresponding coupling assignment retain a gap at least
$\eta/2$ in $g_B$. Each ball has positive Gaussian product probability
uniformly over the finite list. Two independent draws now give a
positive lower bound on $\Var g_B$ uniform in the exterior geometry
and $v$. Pack at least $cV$ such cubes for large $L$, with $c$
depending on the fixed temperatures. Equation~\eqref{proj} proves
a positive lower bound on the least eigenvalue of $\Cov Z_L$ and
therefore on that of the limiting covariance.

\section{From grids to continuous paths}

We complete Theorem~\ref{process}. The bound \eqref{integral} gives
$\E\int_0^M|X_L'|^2\le 4b_0 M^2$ and $X_L(0)$ has bounded second
moment by Gaussian Poincar\'e. Thus $X_L$ is tight on every compact
interval by the same argument as for \eqref{sob}. Equation
\eqref{gridbound} identifies every finite-dimensional law of the
limit. Consistency on nested compact intervals gives a continuous
centered Gaussian process $G$. The covariance convergence proved in
Section~\ref{grid} and Theorem~\ref{var} give its two-sided increment
estimate from zero.

The functional $\int_0^M|f'|^2$ is lower semicontinuous for the
uniform norm, with value $+\infty$ outside the absolutely continuous
functions having square-integrable derivative. Indeed, along a
uniformly convergent sequence with bounded energies take a weakly
convergent subsequence of derivatives in $L^2$ realizing the lower
limit of the energies. Testing against interval indicators identifies
the limit as the derivative of the limiting path. Weak lower
semicontinuity of the norm then applies. Portmanteau gives
$\E\int_0^M|G'|^2\le4b_0 M^2$. Integer $M$ suffice to obtain almost
sure local absolute continuity. Changing variables gives the same
bound on $[0,M]$ for $A_\tau G$, since the energy on $[0,\tau M]$
is multiplied by $\tau^{-2}$.

For $k\ge2$ let $I_k$ denote piecewise linear interpolation through
$k$ equally spaced nodes in $[0,M]$ including both endpoints. On
each interval Cauchy--Schwarz yields
\[
 \norm{f-I_k f}_\infty
 \le \sqrt{M/(k-1)}\,\norm{f'}_{L^2[0,M]} .
\]
Apply \eqref{gridbound} to the times $\tau$ times these nodes.
Subtracting the zero coordinate and dividing by $\tau^{3/2}$ costs
at most $2\tau^{-3/2}$ as a map from the Euclidean norm to the grid
maximum norm. Interpolation has norm one from that maximum norm to
the path uniform norm. By the path energy bounds and the triangle
inequality,
\[
 W_2(A_\tau X_L,A_\tau G)
 \le C_{d,M}\left(k^{-1/2}+\sqrt{k\delta_L/\tau^3}\right).
\]
Choose $k=1+\lceil\sqrt{\tau^3/\delta_L}\rceil$. For
$\delta_L\le\tau^3\le1$ this has the required grid size since
$p\le1$. It gives the claimed fourth-root bound. Omitting the
subtraction and scaling and using $k=1+\lceil\delta_L^{-1/2}\rceil$
gives the unscaled assertion, increasing constants for bounded sizes.

Finally if $\delta_L/\tau^3\to0$, the comparison transfers each
subsequential limit to the Gaussian processes $A_\tau G$. Centered
Gaussian laws on each fixed grid are closed under weak convergence.
At fixed $u>0$ their marginal variances are between $cu^3$ and
$Cu^3$ for sufficiently small $\tau$, as are those of $\tX$ by
Theorem~\ref{var}. The two standard deviations differ by at most
the scalar $W_2$ error, by the reverse triangle inequality in $L^2$.
Dividing by the actual standard deviation of $\tX(u)$ consequently
gives a standard normal limit. Theorem~\ref{process} follows.

\appendix
\section{Information across the central plane}\label{cut}

The entropy on a plane controls how much common randomness suffices
to sample the spin strings on opposite sides. The pairs in
Section~\ref{pairs} show why the two sides need to share information
even though the temperature is low.

At fixed disorder and temperature split the box between $P$ and
the plane immediately to its right. Write $Q_{ik}$ for the joint
probabilities of the left and right strings $i,k$, using the uniform
ground law at zero. Define
\[
 h(Q)=-2\log_2\norm{\sqrt Q}_{\rm op},
\]
where the square root is entrywise and the norm is the largest
singular value. Equivalently $2^{-h(Q)/2}$ is the largest affinity
$\sum_{ik}\sqrt{Q_{ik}a_i b_k}$ with a product law $a\otimes b$.
This follows from the variational norm formula and nonnegativity
of the entries.

Let $C_\epsilon^{\rm seed}(Q)$ be the infimum of the Shannon entropy
in bits of a discrete shared seed from which two parties, using
independent private randomness, generate the two strings to total
variation error at most $\epsilon$. The disorder is known to both
parties. This measures entropy of shared randomness. For background
on the relation between producing bipartite distributions and
matrix factorizations, see Jain et al.~\cite{JSWZ}. We also consider
two complex approximation problems with entrywise $\ell^1$ error
at most $\epsilon$. Let $r_\epsilon(Q)$ be the minimum matrix rank
approximating $Q$. Let $w_\epsilon(Q)$ be the smallest $w$ for which
$Q_{ik}Q_{jl}$ is approximated by a sum of two arrays of ranks at
most $w$ when written as matrices on $ij\mid kl$ and $il\mid jk$,
respectively. Here $i,j$ index left strings and $k,l$ index right
strings. Error is measured after summing, allowing cancellations.

\begin{theorem}[Sampling and approximation on the cut]\label{cutres}
In free Gaussian cubes, almost surely eventually,
\[
 h(Q)\le\Ent(\sigma_P)\le\Ent_{1/2}(\sigma_P)
 \le C(mT+\log L)\qquad(0\le T\le1).
\]
Uniformly for $0<T\le1$ with $mT\ge C_0\log L$, $h(Q)\ge cmT$.
For every fixed $0<\epsilon<1$ in this range,
\[
 C_\epsilon^{\rm seed}(Q)\asymp_\epsilon mT,\qquad
 \log_2 r_\epsilon(Q)\asymp_\epsilon mT,\qquad
 \log_2 w_\epsilon(Q)\asymp_\epsilon mT .
\]
The seed bound holds also for $\epsilon=0$. For any iid atomless
real bond law, with no moment assumption, almost surely
\[
 \lim_{\eta\downarrow0}\limsup_{L\to\infty}
 \sup_{0\le T\le\eta}\frac{\Ent_{1/2}(\sigma_P)}m=0 .
\]
The same vanishing holds for $h(Q)$, $\Ent(\sigma_P)$ and
$C_0^{\rm seed}(Q)$.
\end{theorem}

\begin{proof}
Conditioning on the spins on $P$ separates the two sides. This holds
also at zero by minimizing separately for every feasible separator
value. Thus the separator can serve as an exact shared seed.
Restricting $\sqrt Q$ to rows with a given separator value $z$ gives
a matrix of rank at most one with squared Frobenius norm
$\Prob_T(\sigma_P=z)$, where $\Prob_T$ denotes the fixed-disorder
spin law. Its operator norm is no larger than that of $\sqrt Q$.
Hence $h(Q)\le-\log_2\max_z\Prob_T(\sigma_P=z)\le\Ent(\sigma_P)$.
The upper entropy and atomless assertions follow from
\eqref{entnet} and \eqref{atomless}.

\paragraph{A contraction in each successful cube.}
Take the successful cubes across the plane from \eqref{interval}
at the largest dyadic $B\le\beta=1/T$. Under the stated condition,
there are at least $cmT$ such cubes almost surely eventually.
First fix all spins outside them. Given this exterior the cubes
are independent. In each, both aligned pair orientations have
conditional marginal probability at least $p_0=e^{-2}2^{-7^d}$ by
comparing a conditional minimizer and its reversal on the pair.
Every disagreeing pair assignment costs at least one above the
conditional minimum. Thus the total conditional probability of
disagreement is at most $2^{7^d}e^{-\beta}$. For $B$ above a fixed
threshold this is at most $p_0/2$. The two by two matrix of square
roots of pair probabilities has determinant at least $p_0/2$, since
the product of its diagonal entries is at least $p_0$ and the
off-diagonal product is at most the disagreement probability.
Its squared Frobenius norm is one, so its squared operator norm is
at most $1-p_0^2/4$.

The same bound holds for the entire conditional cube. Indeed,
partition its square-root matrix into blocks indexed by the two
endpoint spins. Replacing each block by its Frobenius norm bounds
the operator norm from above. For unit vectors on either side,
bound each block bilinear form by this norm times the lengths of
the corresponding vector parts, then use the variational formula.
The resulting small matrix is exactly the pair matrix. By tensor
products the conditional squared norm is at most
$(1-p_0^2/4)^{cmT}$. To remove the exterior conditioning, group the
full square-root matrix into blocks indexed by the exterior strings
on the two sides. Replacing each block by its operator norm also
bounds the full operator norm from above by the same bilinear
argument. The squared Frobenius norm of this last matrix is the
average conditional squared operator norm, since each block is the
conditional square-root matrix times the square root of the
exterior probability.

For the finitely many smaller dyadic $B$ condition on all spins
except the marked pairs of successful cubes. Each conditional pair
matrix has entries proportional to
$\exp(\beta(Jst+fs+gt)/2)$, $s,t\in\{-1,1\}$, with
$J\in[K,K+1]$ and $|f|,|g|\le q$. Its determinant is nonzero
because $e^{\beta J}-e^{-\beta J}>0$. Compactness of the parameter
range bounds its squared operator norm strictly below one after
normalization to unit Frobenius norm. The same product and exterior
bounds apply. This proves $h(Q)\ge cmT$ throughout the stated range.

\paragraph{Lower bounds for the three costs.}
Write $h=h(Q)$. Suppose a sampling procedure gives a law $Q'$
within total variation $\epsilon$ of $Q$ and put $R=Q'_X\otimes Q'_Y$,
the product of its marginals. On the event $E=\{Q>2^{h/2}R\}$ we
have $R(E)\le 2^{-h/2}$. On the complement,
$Q\le 2^{h/4}\sqrt{QR}$ pointwise, so $Q(E^c)\le2^{-h/4}$ by the
affinity bound. Applying the log-sum inequality to the partition
$\{E,E^c\}$ gives
\[
 I_{Q'}(X\,;Y)\ge Q'(E)\log_2(1/R(E))-1
 \ge (1-\epsilon-2^{-h/4})h/2-1
\]
when the last coefficient of $h/2$ is nonnegative, and the final
lower bound is trivial otherwise. Conditional independence given
the seed bounds mutual information by seed entropy.

For a complex matrix $M$ write $s=\sum|M_{ik}|$ and $r=\rank M$.
We claim
\begin{equation}\label{signed}
 \left(\sum_{ik}\min\{Q_{ik},|M_{ik}|\}\right)^3\le2^{-h}rs^2.
\end{equation}
For $s>0$ let $a,b$ be the marginals of $|M|/s$. Drop zero rows and
columns and put $D_{ik}=M_{ik}/(s\sqrt{a_i b_k})$. The operator norm
of $D$ is at most one by Cauchy--Schwarz under $|M|/s$ applied to
$|u_i|/\sqrt{a_i}$ and $|v_k|/\sqrt{b_k}$ for unit vectors $u,v$.
Its squared Frobenius norm is then at most $r$. Bound each minimum
by
\[
 Q_{ik}^{1/3}|M_{ik}|^{2/3}
 =s^{2/3}(\sqrt{Q_{ik}a_i b_k})^{2/3}|D_{ik}|^{2/3}.
\]
Summing and using H\"older with powers $3/2$ and $3$ gives
\eqref{signed} by the affinity bound. The case $s=0$ is immediate.

At entrywise $\ell^1$ error at most $\epsilon$, we have
$s\le1+\epsilon$ and the sum of the minima is at least $1-\epsilon$.
Therefore $r_\epsilon(Q)\ge(1-\epsilon)^3 2^h/(1+\epsilon)^2$.
For the two copies, sum over $j,l$. The target becomes $Q_{ik}$,
entrywise error cannot increase, and every rank-one term on either
partition becomes a product of a function of $i$ and a function of
$k$. Thus $2w_\epsilon(Q)\ge r_\epsilon(Q)$. As $mT\to\infty$ in
the stated range, these inequalities prove all lower orders.

\paragraph{Upper bounds.}
We have already exhibited the exact seed. For $\epsilon>0$ retain
in the corresponding mixture of product laws only separator values
whose negative log probability in bits is at most
$4\Ent(\sigma_P)/\epsilon$. Markov's inequality gives discarded mass
at most $\epsilon/4$ and the retained mixture has rank at most
$2^{4\Ent(\sigma_P)/\epsilon}$. Use its tensor square on $ij\mid kl$
with zero on the second partition. The discarded mass is at most
$\epsilon/2$ and the rank is at most the square of the preceding
bound. This proves the upper orders and completes the proof.
\end{proof}

\paragraph*{Author's note.}
OpenAI Codex developed the arguments and drafted the paper at the author's
direction. Separate Codex reviewers checked the underlying proof notes.
The cited theorems are used as stated. This working paper has not undergone
human peer review. It is distributed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.

\end{document}